\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{microtype,xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\hypersetup{pdftitle={Sparse-port rigidity of calibrated nonlinear diffusions},pdfauthor={Mark Gladden},pdfsubject={Calibrated diffusion identification and thermodynamic reversibility}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}\newtheorem{definition}{Definition}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\WR}{\mathrm{WR}}
\newcommand{\mc}{\mathcal C}
\newcommand{\1}{\mathbf 1}
\title{Sparse-port rigidity of calibrated nonlinear diffusions}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{11 November 2026}
\begin{document}
\twocolumn[{\maketitle
\begin{abstract}
Can a single forced and observed coordinate determine whether a hidden diffusion is at equilibrium? Linear Gaussian models can have identical controlled output laws and different full entropy production. For quartic equilibrium references, we give a sufficient condition that removes this ambiguity: a fourth-derivative contraction must be cyclic at the observed coordinate. With known equal dimension, constant calibrated diffusion, full stationary support, and valid generator-word derivatives, a finite certificate identifies polynomial competitors of a prescribed degree bound up to a port-preserving affine isometry. The identified competitor is reversible. Odd cubic competitors admit a shorter certificate using controlled means and second moments. A separable quartic trimer fails the cyclicity condition. For this reference, 39 word tests give a local exclusion. A finite Poisson expansion first forces nearby unnormalized competitors with a common 22nd-moment bound into the required normalized neighborhood. Finite-observable $C^5$ regularity and an exact factorization then exclude nonzero covariance-cloak parameters at every shrinking scale in this moment-controlled class. Exact computations and scoped Lean proofs verify specified finite identities; the global rigidity and parameter-response arguments remain written mathematical proofs.
\end{abstract}
\vspace{0.6em}}]

\section{Introduction}\label{sec:intro}
An equilibrium-looking time series need not come from an equilibrium system. Hidden variables can carry stationary currents that projection fails to reveal, and cross-correlations can contain thermodynamic information absent from a scalar record~\cite{crisanti2012,busiello2023}. Even active forcing of the observed coordinate does not always resolve this ambiguity. A calibrated Gaussian model can admit an entire family of physically inequivalent realizations with the same controlled output law. We call such hidden realization freedom a \emph{cloak}.

The question here is whether intrinsic nonlinearity can remove that ambiguity when the experiment still uses only one conjugate input/output coordinate. We compare existing diffusion models from their stationary controlled output data. We do not assume access to the driving Brownian path, independently prepared hidden states, or a second actuator. The state dimension and diffusion calibration, however, are substantial prior information.

Our main result gives an explicit sufficient condition on a quartic equilibrium reference. A cyclic contraction of its fourth derivative lets the port algebra synthesize a full coordinate frame. In a competing model those synthesized functions need not initially be linear. Expectations of their \emph{squared metric residuals} force a pointwise constant metric, and equal dimension then forces an affine frame. Finite weak drift tests finish the identification. The result is global within each prescribed polynomial degree class, rather than a perturbative continuation argument.

A separable quartic does not satisfy this criterion. We treat the three-coordinate separable reference by a different local method. The proof first establishes exclusion in a normalized coefficient neighborhood, using a finite exact obstruction and an actual parameter-response theorem. A second argument derives the normalization for nearby matching competitors with a common finite-moment bound. Theorem~\ref{thm:global} gives the global cyclic result, Proposition~\ref{prop:cubic} its economical odd-cubic form, Theorem~\ref{thm:local} the normalized local result, and Theorem~\ref{thm:bootstrap} the moment-controlled extension. The examples in Section~\ref{sec:controls} show why nonlinearity alone is insufficient.

\subsection{Relation to realization and identification}
Covariance freedom in Gaussian realization is classical. Van der Schaft and Willems review the covariance and Lyapunov description of minimal Gaussian realizations~\cite[Theorem 2]{vds1984}, crediting its earlier development in realization theory. Our linear examples specialize this freedom to a calibrated physical port and quantify the resulting entropy production. Lindquist, Mitter, and Picci construct nonlinear stochastic realizations using Wiener chaos~\cite{lmp1982}. Their concluding remarks explicitly limit the minimality notion to chaos-decomposed states and leave open smaller realizations outside that class. Taylor and Pavon also address nonlinear stochastic realization~\cite{tp1988,tp1989}; their full texts were not available for the present comparison.

Differential-operator algebras are established tools in identification and filtering. Krishnaprasad, Marcus, and Hazewinkel formulate joint state/parameter identification as nonlinear filtering and analyze its current and estimation algebras~\cite[Section 1]{kmh1983}. Hazewinkel, Marcus, and Sussmann use related methods to rule out finite-dimensional filters for cubic-sensor conditional statistics~\cite[Theorem 2.10]{hms1983,hms1984}. Our ensemble identification problem does not ask for a finite-dimensional filter or recovery of individual hidden noise trajectories.

The causal-functional rank approach also has a direct predecessor in Hijab~\cite[pp. 425--426]{hijab1983a}: the preview states an introductory rank bound for a Brownian functional admitting a finite-dimensional realization. We inspected those two pages, not the rank construction, proof or complete chapter. Veeravalli and Raginsky build on this approach using functional It\^o calculus for a supplied continuous semimartingale driver~\cite{vr2024,vr2025}. Their expanded manuscript gives local analytic coefficient realization under finite Lie rank and factorial growth (Theorem 4), and a bilinear construction under finite Hankel rank (Theorem 5), together with local approximation statements. Here the premise is equality of controlled laws without a common driver coupling. The conclusion identifies an existing same-dimensional competitor under explicit calibration and model-class restrictions.

Clark and Crisan give a close scalar-observation result~\cite[Example 2.1 and Proposition 6.1]{cc2024}: one known real-analytic exponential-sum observation recovers a Brownian state of arbitrary dimension, for suitable nondegenerate coordinate coefficients. Iterated quadratic covariations and limiting reconstruction reveal the state in their augmented observation filtration. Their Proposition 4.1 and Corollary 4.2 also relate recovery from higher-dimensional observations to fine total asymmetry and isometry geometry. Thus scalar nonlinear state recovery is already established. Here we instead compare unknown drift models from stationary controlled laws through a fixed coordinate port. Under the stated dimension, calibration and polynomial-class restrictions, finite ensemble word tests force an affine frame and identify the full drift.

The contribution is the calibrated finite word certificate, its reference-side cyclicity condition and full drift conclusion, together with the separate local theorem and its moment-controlled normalization argument. Local-isometry rigidity, positivity of squared residuals, polynomial density, Gaussian realization, and finite Poisson expansions are classical ingredients. The stationary Poisson method is developed, for example, by Mattingly, Stuart, and Tretyakov~\cite{mst2010}; their torus setting does not directly establish the unbounded cubic result proved here. The comparisons above concern the inspected statements; incomplete historical access precludes a firstness or exhaustive non-subsumption claim.

\section{Models and available data}\label{sec:model}
Let the reference on $\R^n$ have backward generator
\begin{equation}\label{eq:reference}
\begin{split}
L&=\Delta+b\cdot\nabla,\qquad b=-\nabla V,\\
V(x)&=\tfrac12 x^{\top}Ax+V_4(x),\qquad A=A^{\top}>0,
\end{split}
\end{equation}
where $V_4$ is a strictly positive homogeneous quartic: $V_4(x)>0$ for $x\ne0$. We force and observe the first coordinate. Thus $D=\partial_1$, $Y=M_{x_1}$, and force $f_t$ adds $f_tD$ to the generator. The unit-diffusion convention is
\begin{equation}\label{eq:sde}
\dd X_t=(b(X_t)+e_1 f_t)\dd t+\sqrt2\,\dd W_t.
\end{equation}
All physical coordinates are even under time reversal. For density $\rho$ and constant diffusion $\Sigma>0$, write
\begin{equation}\label{eq:entropy}
 j=\widetilde b\rho-\Sigma\nabla\rho,\qquad
 \sigma=\int\frac{j^{\top}\Sigma^{-1}j}{\rho}\,\dd z.
\end{equation}
This is full-state isothermal entropy production, in units with temperature and Boltzmann's constant absorbed. It is not entropy inferred from the projected path.

A competitor has the same known dimension, state space $\R^n$, and port, with
\begin{equation}\label{eq:competitor}
\widetilde L=\Sigma:\nabla^2+\widetilde b(z)\cdot\nabla,
\qquad \Sigma=\Sigma^{\top}>0,\quad \Sigma e_1=e_1.
\end{equation}
The principal physical case is $\Sigma=I$. The extension in \eqref{eq:competitor} allows an unknown constant hidden diffusion block; calibration is the \emph{entire vector identity} $\Sigma e_1=e_1$, not only $\Sigma_{11}=1$. Solutions are nonexplosive and are initially prepared in their respective stationary probabilities $\mu,\widetilde\mu$. We require full support and the integrability specified below.

For a word $W$ in the letters $L,D,Y$, let $|W|$ be its length and $\ell(W)=\mu(W1)$. Composition acts from right to left. Controlled multitime moments have the form
\begin{equation}\label{eq:moments}
\mu e^{t_1(L+f_1D)}Y^{p_1}\cdots
 e^{t_k(L+f_kD)}Y^{p_k}1,
\end{equation}
with all $t_i\ge0$. Mixed right derivatives at zero durations insert $L+f_iD$. Two calibrated bounded force levels, for example $0,1$, isolate $D$ by subtraction. Powers of $Y$ are repeated output observations. Thus signed commutators are combinations of forward experiments, not negative-time dynamics.

\begin{definition}[Word regularity]\label{def:wr}
$\WR(N)$ means that the required moments and mixed right derivatives through word length $N$ are finite, and their generator formulas from \eqref{eq:moments} hold for the test functions involved. $\WR(\infty)$ means this at every finite order.
\end{definition}
The theorems use equality of the indicated word data. Equality of controlled output laws implies it under word regularity. Mere positive recurrence is not substituted for this hypothesis. For polynomial drifts, a useful sufficient condition is
\begin{equation}\label{eq:lyap-sufficient}
 z^{\top}P\widetilde b(z)\le C-c|z|^2,
 \qquad P=P^{\top}>0,\quad c>0.
\end{equation}
A small exponential quadratic Lyapunov function then supplies moments under bounded forcing. Stopped It\^o formulas and repeated finite-order expansions justify the word identities. The same argument applies to smooth drifts whose derivatives of each fixed order have polynomial growth. These are sufficient conditions, not a characterization of word regularity.

\section{Global rigidity for cyclic quartics}\label{sec:global}
Define the symmetric constant contraction and its Krylov matrix by
\begin{equation}\label{eq:cyclic}
\begin{gathered}
 H_{ij}=-\partial_1^2\partial_i\partial_jV_4,\qquad G=K^{\top}K,\\
 K=[e_1,He_1,\ldots,H^{n-1}e_1].
\end{gathered}
\end{equation}
We call the reference cyclic if $\det K\ne0$.

\begin{theorem}[Finite polynomial identification]\label{thm:global}
Let \eqref{eq:reference} be cyclic. Fix a finite degree cap $d\ge0$, put $r=\max(d,3)$, and set
\begin{equation}\label{eq:wordbound}
 N=(r+3)(4n-3).
\end{equation}
Let \eqref{eq:competitor} have polynomial drift of degree at most $d$, a full-support stationary law, and $\WR(N)$. Assume the reference and competitor agree on all word data of length at most $N$ (it suffices to agree on the tests constructed below). Then an invertible $T$ and vector $a$ satisfy
\begin{equation}\label{eq:affine}
\begin{gathered}
 T\Sigma T^{\top}=I,\quad Te_1=e_1,\quad
 e_1^{\top}T=e_1^{\top},\quad a_1=0,\\
 T\widetilde b(z)=b(Tz+a)\qquad(z\in\R^n).
\end{gathered}
\end{equation}
The competitor is reversible and $\sigma=0$. If $\Sigma=I$, $T$ is orthogonal. If the competitor drift is odd, $a=0$.
\end{theorem}
The statement is global in the competitor coefficients and state space. It allows nongradient, nonodd, higher-degree competitors, but fixes $d$ before choosing a finite test. It supplies no degree-uniform finite certificate for all polynomials.

\subsection{Universally synthesized multipliers}
For multiplication operators define
\begin{equation}\label{eq:carre}
\begin{gathered}
 \mc_L(M_f,M_h)=\tfrac12[[L,M_f],M_h]=M_{\Gamma_L(f,h)},\\
 \Gamma_L(f,h)=\nabla f^{\top}\Sigma\nabla h.
\end{gathered}
\end{equation}
The diffusion matrix is $I$ for the reference. Calibration gives
\begin{equation}\label{eq:multiplier}
\begin{gathered}
 B=[L,Y]-2D=M_{b_1},\qquad Q_0=Y,\\
 Q_{k+1}=[D,\mc_L(Q_k,B)].
\end{gathered}
\end{equation}
Every $Q_k$ is a multiplication operator in \emph{both} models. In the competitor, writing $Q_k=M_{h_k}$ gives
\begin{equation}\label{eq:recursion}
 h_0(z)=z_1,\qquad
 h_{k+1}=\partial_1\Gamma_{\widetilde L}(h_k,\widetilde b_1).
\end{equation}
These functions may be nonlinear. In the reference, symmetry of the fourth derivative of $V_4$ gives, for a constant vector $v$,
\begin{equation}
 \partial_1\Gamma_L(v\cdot x,b_1)=(Hv)\cdot x.
\end{equation}
Consequently $h_k(x)=(H^ke_1)\cdot x$ and $h(x)=K^{\top}x$.

\subsection{Squares recover a pointwise metric}
For $0\le i,j<n$, form
\begin{equation}\label{eq:square}
 S_{ij}=\mc_L(Q_i,Q_j)-G_{ij}I.
\end{equation}
It vanishes in the reference. In the competitor, equality of the scalar data for $S_{ij}^2$ says
\begin{equation}\label{eq:metric-square}
 \int\bigl(\nabla h_i^{\top}\Sigma\nabla h_j-G_{ij}\bigr)^2
 \,\dd\widetilde\mu=0.
\end{equation}
By continuity, nonnegativity, and full support,
\begin{equation}\label{eq:metric}
 Dh(z)\Sigma Dh(z)^{\top}=G\quad\hbox{for every }z.
\end{equation}
Equality of an averaged Gram matrix alone would not justify this conclusion. The measured square and universal multiplication identity are essential.

\begin{lemma}[Same-dimensional metric rigidity]\label{lem:affine}
A $C^2$ map $h:\R^n\to\R^n$ satisfying \eqref{eq:metric}, with constant positive definite $\Sigma,G$, is affine: $h(z)=Cz+c$, with $C\Sigma C^{\top}=G$.
\end{lemma}
\begin{proof}
Whiten domain and range to obtain $DF\,DF^{\top}=I$. Since the Jacobian is square, also $DF^{\top}DF=I$. Set $E_a=\partial_aF$ and $t_{abc}=\langle\partial_aE_b,E_c\rangle$. Equality of mixed partials makes $t$ symmetric in $a,b$; differentiating $\langle E_b,E_c\rangle=\delta_{bc}$ makes it antisymmetric in $b,c$. Cycling these symmetries gives $t=-t$, so all second derivatives vanish. Connectedness makes $DF$ constant.
\end{proof}
This classical local-isometry argument fails in this form if extra hidden dimensions are allowed. Set $T=K^{-\top}C$, $a=K^{-\top}c$. The identity $h_0=z_1$ gives $e_1^{\top}T=e_1^{\top}$ and $a_1=0$. Then $T\Sigma T^{\top}=I$ and $\Sigma e_1=e_1$ imply $Te_1=e_1$. Thus the affine frame preserves both port maps.

\subsection{Weak tests identify the drift}
In synthetic coordinates $q=K^{\top}x$, let
\begin{equation}\label{eq:beta}
 \beta(q)=K^{\top}b(K^{-\top}q).
\end{equation}
For each $i$ and multiindex $|\alpha|\le r$, test
\begin{equation}\label{eq:weak}
 \ell\bigl(Q^\alpha LQ_i-Q^\alpha\beta_i(Q)\bigr)=0.
\end{equation}
Here $Q^\alpha$ denotes commuting multiplication operators. These identities hold pointwise in the reference. After Lemma~\ref{lem:affine}, their competitor values are
\begin{equation}\label{eq:residual}
 \int h(z)^\alpha R_i(h(z))\,\dd\widetilde\mu(z)=0,
\end{equation}
where $R_i(q)=C_i\cdot\widetilde b(C^{-1}(q-c))-\beta_i(q)$ has degree at most $r$. Taking the linear combination with the coefficients of $R_i$ gives $\int R_i(h)^2\dd\widetilde\mu=0$. This is a proof-side combination; the experiment does not need to know the unknown coefficients. Full support and invertibility of $h$ give $R_i=0$ everywhere, hence \eqref{eq:affine}.

It follows that $\widetilde b=-\Sigma\nabla_z V(Tz+a)$, with stationary density proportional to $e^{-V(Tz+a)}$. The full current in \eqref{eq:entropy} is zero. If $\widetilde b$ is odd, then $b(a)=0$. But
\begin{equation}
 x\cdot\nabla V(x)=x^{\top}Ax+4V_4(x)>0\quad(x\ne0),
\end{equation}
so $a=0$. This proves the stated thermodynamic and parity conclusions.

\subsection{Finite word count}
Let $s=4n-3$. From \eqref{eq:multiplier}, $|B|\le2$ and $|Q_k|\le4k+1\le s$. A squared metric test uses at most $4s+2$ letters; a drift test uses at most $(r+3)s$. Since $r\ge3$, the bound \eqref{eq:wordbound} covers both. There are $n(n+1)/2$ squared metric tests and $n\binom{n+r}{r}$ drift tests. Each expanded $Q_k$ has at most $k+1$ output letters, so output moments of order at most $n(r+3)$ suffice. These are sufficient exact-data bounds, not optimal experiment counts or statistical rates.

\begin{corollary}[Smooth competitors]\label{cor:smooth}
The conclusion of Theorem~\ref{thm:global} holds for a smooth competitor with the same structural assumptions, all required word equalities, $\WR(\infty)$, some exponential invariant moment of $|z|$, and $\widetilde b\in L^2(\widetilde\mu)$.
\end{corollary}
The multiplier and metric steps are unchanged. After affine identification, each drift residual is in $L^2$ and orthogonal to every polynomial. Polynomials are dense for a probability with an exponential moment: if $f\in L^2$ is orthogonal to all polynomials, $f\dd\mu$ has a smaller exponential moment by Cauchy--Schwarz. Its Fourier--Laplace transform is analytic near the real domain, all derivatives at zero vanish, and analytic continuation followed by Fourier uniqueness gives $f\dd\mu=0$. The smooth conclusion uses all degrees and is not a finite certificate.

\section{Genericity and an economical cubic case}\label{sec:generic}
The cyclic condition is open, dense, and of full Lebesgue measure in the coefficient cone of strictly positive homogeneous quartics. Indeed, $\det K$ is a polynomial in the quartic coefficients. It is not identically zero in that cone: for $n\ge2$, take
\begin{equation}\label{eq:positiveexample}
 V_4(x)=\tfrac14|x|^4+\varepsilon x_1^2
                \sum_{i=1}^{n-1}x_ix_{i+1},\qquad
 0<|\varepsilon|<\tfrac14.
\end{equation}
The perturbation is bounded in magnitude by $|\varepsilon||x|^4$. Its $H$ is symmetric tridiagonal with diagonal $(-6,-2,\ldots,-2)$, first off-diagonal $-6\varepsilon$, and remaining off-diagonals $-2\varepsilon$. Thus
\begin{equation}
 \det K=\prod_{j=1}^{n-1}H_{j+1,j}^{\,n-j}\ne0.
\end{equation}
The zero set of a nonzero polynomial has empty interior and measure zero. For $n=1$, $K=[1]$ and cyclicity is automatic. This condition is sufficient; its failure is not a proof of nonidentifiability.

For the trimer with $\varepsilon=1/20$,
\begin{equation}\label{eq:exampleH}
 H=\begin{pmatrix}-6&-3/10&0\\-3/10&-2&-1/10\\0&-1/10&-2\end{pmatrix},
 \qquad \det K=-9/1000.
\end{equation}
Replacing $V_4$ by $gV_4$ gives $K_g=\overline K\diag(1,g,\ldots,g^{n-1})$. At every $g>0$ cyclicity holds, but for this unnormalized construction
\begin{equation}\label{eq:conditioning}
 \kappa_2(K_g)=\Theta(g^{-(n-1)}),\qquad
 \kappa_2(K_g^{\top}K_g)=\Theta(g^{-2(n-1)}).
\end{equation}
The first column keeps the largest singular value bounded below; the smallest is comparable to $g^{n-1}$ by multiplying with the fixed invertible $\overline K$. These are conditioning statements for the displayed frame. Rescaling its columns changes the condition number and the corresponding measurement errors; the plot supplies no coordinate-independent lower bound or minimax sample-complexity estimate.

\begin{proposition}[Odd cubic efficiency]\label{prop:cubic}
For the cyclic reference and same-dimensional odd degree-at-most-three competitors with physical diffusion $I$, $\WR(12n-7)$ and the constructed word equalities suffice for a port-preserving orthogonal equivalence. Only controlled means and two-time second moments are needed.
\end{proposition}
The efficient construction is different from the universal multiplier proof. Define
\begin{equation}\label{eq:cubic-recursion}
\begin{split}
 D_0&=D,\quad Y_0=Y,\\
 D_{k+1}&=[D,[D,[D_k,L]]],\\
 Y_{k+1}&=[D,[D_k,[L,Y]]].
\end{split}
\end{equation}
For every odd cubic competitor, $D_k$ is a constant derivative and $Y_k$ a linear multiplication. Their scalar Gram and cross-pairings are constants. Matching both to the positive definite reference Gram forces conjugate frames. Third derivatives of the synthesized drift multipliers recover the cubic coefficients, and a quadratic subtraction recovers the linear coefficients. Appendix~\ref{app:cubic} gives the complete coefficient formulas and word count.

For $n=3$, this bound is 29 letters and two output factors. The more general Theorem~\ref{thm:global} gives 54 letters and at most 18 output factors for cubic competitors, or 90 letters and at most 30 output factors for degree seven. The larger bound buys a broader competitor class; the economical proof cannot be applied unchanged to higher-degree drift.

\section{Why calibration and full drift tests matter}\label{sec:controls}
\subsection{Gaussian covariance freedom}
Let $A=A^{\top}>0$, $e=e_1$, and assume $(A,e)$ is controllable. If a symmetric $X$ satisfies
\begin{equation}\label{eq:gauge}
 Xe=XAe=0,\quad Q=I+\tfrac12(AX+XA)>0,
 \quad C=A^{-1}+X,
\end{equation}
then $Qe=e$ and $AC+CA=2Q$. In intermediate coordinates, compare drift $-Ax$ with diffusion $Q$ to the reference with diffusion $I$. Whitening by $S=Q^{-1/2}$ gives a physical unit-diffusion model with drift $-SAS^{-1}r$ and the same port. Its free output covariance and force-response kernel are
\begin{equation}\label{eq:gaussian-data}
 e^{\top}e^{-At}Ce=e^{\top}e^{-At}A^{-1}e,
 \qquad e^{\top}e^{-At}e.
\end{equation}
The free output processes are Gaussian. Their common law and response kernel give the same Volterra equation for every shared well-posed causal port controller. Hence the entire controlled output law agrees, not only its passive covariance. Appendix~\ref{app:gaussian} gives the stationary-preparation and completeness arguments, relating this construction to classical realization~\cite{vds1984}.

Writing $J=(AX-XA)/2$, its entropy production is
\begin{equation}\label{eq:gaugeentropy}
 \sigma(X)=\tr(C^{-1}J^{\top}Q^{-1}J).
\end{equation}
Controllability implies $\sigma(X)>0$ for every nonzero admissible $X$. On each nonzero covariance ray, it becomes unbounded at a singular-whitening endpoint. The physical drift need not remain bounded there.

For the trimer used below,
\begin{equation}\label{eq:trimer}
\begin{gathered}
 A=\begin{pmatrix}2&-1&0\\-1&2&-1\\0&-1&2\end{pmatrix},\qquad
 Q(u)=\begin{pmatrix}1&0&0\\0&1&u\\0&u&1-4u\end{pmatrix},\\
 X=-2u e_3e_3^{\top}.
\end{gathered}
\end{equation}
The physical interval and entropy are
\begin{equation}\label{eq:interval}
 -2-\sqrt5<u<-2+\sqrt5,\qquad
 \sigma(u)=\frac{4u^2}{1-4u-u^2}.
\end{equation}
The relaxation eigenvalues stay $2-\sqrt2,2,2+\sqrt2$. Unbounded entropy here is not caused by closing that spectral gap.

\subsection{Nonlinear examples with hidden current}
Nonlinearity at the observed coordinate alone does not remove this freedom. In the trimer, even a middle-coordinate quartic can remain cloaked. In intermediate coordinates add
\begin{equation}\label{eq:middle}
 -g_1x_1^3 e_1-g_2x_2^3 e_2,\qquad g_1,g_2\ge0,
\end{equation}
with no terminal quartic. The first two coordinates have the same free Gaussian path law and the same two-coordinate deterministic response kernel for all admissible $u$. The same nonlinear Volterra map therefore gives identical first-coordinate controlled laws. After whitening only the first port is asserted to remain a conjugate physical input/output port. The full entropy is
\begin{equation}\label{eq:middleentropy}
 \sigma=\frac{u^2}{1-4u-u^2}
              \left(4+3g_2\E[x_2^2]\right)>0\quad(u\ne0).
\end{equation}
The invariant density and integration-by-parts verification appear in Appendix~\ref{app:gaussian}. This example lies outside the strictly positive three-coordinate quartic cone. It shows that nonlinear drift, without the cyclicity and model assumptions of Theorem~\ref{thm:global}, need not reveal dissipation.

\subsection{Why the invariant density does not suffice}
A second control explains why \eqref{eq:weak} is needed after metric identification. Given the reference potential $V$, let $J$ be a constant skew matrix supported in the hidden plane and add
\begin{equation}\label{eq:hidden-current}
 c(x)=V(x)J\nabla V(x)
\end{equation}
to the drift. Then $c\cdot\nabla V=0$ and $\nabla\cdot c=0$, so $e^{-V}$ stays invariant. This is an instance of the established Gibbs-preserving nonreversible-current construction~\cite{dlp2016}. The perturbation has degree at most seven and leaves $b_1$ unchanged; therefore the synthesized multipliers and their metric tests agree with the reference. Yet a nonzero $c$ gives a nonzero current. The weak drift tests detect it. Thus matching the frame and invariant density still leaves a current unless the full drift tests are imposed.

\begin{figure*}[t]
\centering\includegraphics[width=0.94\textwidth]{limits.pdf}
\caption{Two distinct limits of exact inference. Left: the positive branch of the trimer's linear cloak, with $u_+=-2+\sqrt5$, has increasing full entropy while controlled output laws remain identical; $Q$ becomes singular only at the excluded endpoint. Right: for the cyclic cross-quartic example \eqref{eq:exampleH}, the displayed unnormalized frame becomes poorly conditioned as its strength $g$ decreases. Solid and dashed curves distinguish the frame and Gram condition numbers even in grayscale. The Gram condition number is calculated as $\kappa_2(K_g)^2$, not by an unstable direct inversion. Curves evaluate the displayed formulas. They are not simulations, statistical error bounds, or bounds on every possible reconstruction method.}\label{fig:limits}
\end{figure*}

\section{An exceptional separable trimer}\label{sec:local}
Now keep $A$ from \eqref{eq:trimer} and use
\begin{equation}\label{eq:separable}
 L_g=\Delta-(Ax)\cdot\nabla-g\sum_{i=1}^3 x_i^3\partial_i,
 \qquad g\ge0.
\end{equation}
For $g>0$ its quartic is strictly positive, but $H=\diag(-6g,0,0)$ and $\rank K=1$. Theorem~\ref{thm:global} does not apply.

\subsection{The physical chart and its normalization}
First let $d(x)$ be an unrestricted odd linear/cubic residual in the 37-dimensional slice $d_{27}=d_{28}=0$, using the coefficient order in Appendix~\ref{app:certificate}. Let $O(\phi)=\exp(\phi J_{\rm rot})$ be the hidden-plane rotation, with $J_{\rm rot}$ defined in that appendix; $O(0)=I$ and $O(\phi)e_1=e_1$. Define
\begin{equation}\label{eq:unnormalizedchart}
\begin{split}
 x&=Q(u)^{1/2}O(\phi)^{\top}r,\\
 \Psi(u,\phi,d)(r)&=O(\phi)Q(u)^{-1/2}[-Ax+d(x)].
\end{split}
\end{equation}
This is a physical unit-diffusion drift with both port maps preserved. At $(u,\phi,d)=(0,0,0)$ the 37 residual axes, together with the cloak and rotation tangents, span all 39 odd linear/cubic coefficient directions: their remaining two-dimensional minor has determinant $-2$ (Appendix~\ref{app:certificate}). The inverse-function theorem therefore gives a local physical coefficient chart for $\Psi$.

Only now impose $d=g c$ and fix the rotation. The intermediate generator is
\begin{equation}\label{eq:chart}
 L_{g,u,c}=Q(u):\nabla^2-(Ax)\cdot\nabla+g c(x)\cdot\nabla,
 \qquad c_{27}=c_{28}=0.
\end{equation}
Coefficient indices are zero based; the omitted entries multiply $x_2\partial_3$ and $x_1\partial_3$. Write $c_{\rm ref}(x)=-(x_1^3,x_2^3,x_3^3)$. The physical normalized family is
\begin{equation}\label{eq:physicalchart}
 \Psi(u,\phi,g c)(r)
 =O(\phi)Q(u)^{-1/2}[-Ax+g c(x)].
\end{equation}
Its $c$ derivative vanishes at $g=0$; it is not the full-rank map used in the preceding chart argument.

The first theorem below assumes the residual coefficient vector is $g c$ with $c$ close to $c_{\rm ref}$. Coefficient proximity alone does not imply this normalization. Theorem~\ref{thm:bootstrap} subsequently derives it from matching and a common moment bound. We work in the outer set
\begin{equation}\label{eq:cone}
\begin{gathered}
 0\le g\le1,\qquad |u|\le\tfrac1{10},\\
 \norm{c-c_{\rm ref}}_\infty\le\tfrac1{180},\qquad c_{27}=c_{28}=0.
\end{gathered}
\end{equation}
and take a smaller relative neighborhood for the conclusion.

\begin{theorem}[Normalized local separable exclusion]\label{thm:local}
There is $\delta>0$ such that, within \eqref{eq:cone}, if
\begin{equation}
 0<g<\delta,\quad |u|<\delta,\quad
 \norm{c-c_{\rm ref}}_\infty<\delta,
\end{equation}
and the 39 stationary word expectations listed in Appendix~\ref{app:certificate} for \eqref{eq:chart} equal those of \eqref{eq:separable}, then $u=0$ and $c=c_{\rm ref}$. After restoring the hidden rotation, the physical competitors are exactly the reference copies in this normalized chart.
\end{theorem}
The conclusion includes all shrinking scales $u(g)$, even ones smaller than every power of $g$, within the stated neighborhood. No explicit usable value of $\delta$ or global separable theorem is established. The moment-controlled entrance into this neighborhood is proved below.

\subsection{What the fixed-cloak obstruction does and does not show}
At each fixed admissible $u$, first stationary response of the 39 words to arbitrary odd linear/cubic retuning gives $F(u)c=r$. A polynomial left-null vector $w_0(u)$ obeys
\begin{equation}\label{eq:fixedobstruction}
\begin{split}
 w_0(u)^{\top}F(u)&=0,\\
 w_0(u)^{\top}r&=24261120\,u^3(4u-1)
\end{split}
\end{equation}
for the all-coordinate quartic. More generally the second line is multiplied by the terminal quartic coefficient. Since the upper endpoint in \eqref{eq:interval} is below $1/4$, this rules out a first-response-regular continuation through every fixed nonzero physical cloak. It does not alone exclude $u(g)\to0$. The 39th word repairs an interior blind point $u=1/8$ of the earlier 38-word list. Appendix~\ref{app:certificate} supplies the finite-polynomial generation and exact witness conventions.

\subsection{The actual local obstruction}
Let $M(g,u,c)$ be the 39-vector of alternative-minus-reference word mismatches, and use rows $I=\{0,\ldots,35,37\}$ for a complement. Write $J_* =\{36,38\}$ for the remaining rows. Lemma~\ref{lem:finite-response} in Appendix~\ref{app:response} gives genuine $C^5$ regularity of this finite map near the reference within \eqref{eq:cone}, including continuous one-sided derivatives at $g=0$. Since the Gaussian cloak gives $M(0,u,c)=0$, the map $E=M/g$ extends as a $C^4$ map to $g=0$. The complement derivative is the invertible matrix
\begin{equation}\label{eq:complement}
\begin{gathered}
 T_* = F(0)[I,\{0,\ldots,38\}\setminus\{27,28\}],\\
 \det T_*=-\frac{905113441949184}{7581329}.
\end{gathered}
\end{equation}
A finite-dimensional extension across $g=0$ and the implicit-function theorem give a unique $C^4$ complement $c(g,u)$ near $c_{\rm ref}$. This extends only function values, not an unphysical negative-$g$ diffusion.

The exact stationary calculation through total degree four in the \emph{full drift} gives
\begin{equation}\label{eq:driftjet}
\begin{split}
 g c(g,u)={}&g c_{\rm ref}+g u c_{11}+g u^2c_{12}+g u^3c_{13}\\
 &+g^2u^2c_{22}+O((g+|u|)^5).
\end{split}
\end{equation}
All vectors, including six nonzero linear entries in $c_{22}$, are retained in the supporting data. Removing those entries breaks complement cancellation. The two remaining full-mismatch coefficients are
\begin{equation}\label{eq:vw}
\begin{gathered}
 v=\begin{pmatrix}30\\-20952\end{pmatrix},\qquad
 w=\begin{pmatrix}-4713/832\\-363/8\end{pmatrix},\\
 \det[v\ w]=-\frac{12484917}{104}.
\end{gathered}
\end{equation}
These are Taylor coefficients, with the powers in \eqref{eq:driftjet}, not unfactored derivatives.

A value jet alone would be insufficient. The additional structural fact is exact first-$u$ invisibility at every small $g$. Define
\begin{equation}\label{eq:tangency}
 H_g=-\partial_3^2+g x_3^3\partial_3.
\end{equation}
Then
\begin{equation}\label{eq:commutator}
 [L_g,H_g]=U+g B_{11},\quad
 U=2\partial_2\partial_3-4\partial_3^2,
\end{equation}
where
\begin{equation}
 B_{11}=-x_3^3\partial_2+(3x_2x_3^2-4x_3^3)\partial_3.
\end{equation}
Moreover $[H_g,D]=[H_g,Y]=0$ and $H_g1=0$. Actual stationary response and cutoff stationarity give $\delta\mu_g(p)=\mu_gH_gp$ in the perturbation direction \eqref{eq:commutator}. Differentiating a word gives $\delta W=[W,H_g]$, so
\begin{equation}\label{eq:cancel}
 \delta[\mu_g(W1)]=\mu_gH_gW1+\mu_g[W,H_g]1=0.
\end{equation}
This is an infinitesimal identity, not a positive-kernel intertwining or finite-$u$ equivalence.

Complement uniqueness now gives $c(g,0)=c_{\rm ref}$ and $c_u(g,0)=c_{11}$. Hence $R(g,u)=E_{J_*}(g,u,c(g,u))$ satisfies $R(g,0)=R_u(g,0)=0$. Hadamard's formula factors $R=u^2T_{\rm red}$ with $T_{\rm red}\in C^2$. The computed jet identifies $T_{\rm red}(0,0)=0$, $\partial_uT_{\rm red}(0,0)=v$, and $\partial_gT_{\rm red}(0,0)=w$. Therefore the \emph{actual} mismatch is
\begin{equation}\label{eq:factored}
 M_{J_*}=g u^2\{u v+g w+\mathcal R(g,u)\},\qquad
 \norm{\mathcal R(g,u)}_1\le C(|u|+g)^2
\end{equation}
locally, with one uniform $C$. The exact two-vector inverse gives
\begin{equation}\label{eq:kappa}
 \norm{u v+g w}_1\ge\kappa(|u|+g),\qquad
 \kappa=\frac{4161639}{727909}.
\end{equation}
For $C(|u|+g)<\kappa$, the braces cannot vanish unless $u=g=0$. If $g>0$ and $u\ne0$, the prefactor is nonzero, a contradiction. If $u=0$, complement uniqueness gives $c=c_{\rm ref}$. This proves Theorem~\ref{thm:local}.

The $u^2$ factor carries the all-scales conclusion. For example, the purely algebraic germ $g u(u-g^3)(u v+g w)$ has the same total-degree-four jet but vanishes at $u=g^3$. It violates \eqref{eq:cancel}. It is a warning against a jet-only proof, not a diffusion counterexample.

\subsection{Entering the normalized neighborhood}\label{sec:bootstrap}
Return to the unrestricted residual $d$ in \eqref{eq:unnormalizedchart}, with the hidden rotation fixed. Put
\begin{equation}\label{eq:unnormalizedgenerator}
 L_{u,d}=L_u+B_d,\qquad
 L_u=Q(u):\nabla^2-(Ax)\cdot\nabla,
\end{equation}
where $B_d=d(x)\cdot\nabla$. The Gaussian invariant law $\nu_u$ of $L_u$ has covariance $A^{-1}-2u e_3e_3^{\top}$. For an arbitrary stationary law $\widetilde\mu$ of $L_{u,d}$, write $\widetilde M(g,u,d)$ for its 39 word values minus the reference values at $L_g$. This notation does not assume a differentiable family of stationary laws.

\begin{theorem}[Moment-controlled normalization]\label{thm:bootstrap}
Fix $K<\infty$. There are $\epsilon_K>0$ and finite constants $K_1,K_2,K_3$ with the following property. Let $L_{u,d}$ be a nonexplosive stationary diffusion in the slice $d_{27}=d_{28}=0$, and let its stationary law satisfy
\begin{equation}\label{eq:commonmoment}
 \widetilde\mu(1+|x|^2)^{11}\le K.
\end{equation}
If $0\le g<\epsilon_K$, $|u|<\epsilon_K$, $\norm{d}_\infty<\epsilon_K$, and the 37 complement values match, $\widetilde M_I=0$, then
\begin{equation}\label{eq:bootstrapbounds}
\begin{gathered}
 \norm{d}_\infty\le K_1g,\\
 \norm{d/g-c_{\rm ref}}_\infty\le K_2|u|+K_3g\quad(g>0).
\end{gathered}
\end{equation}
After decreasing $\epsilon_K$, equality of all 39 word values for $g>0$ implies $u=0$ and $d=g c_{\rm ref}$. Restoring the hidden rotation gives exactly the reference copies in this physical chart.
\end{theorem}
The word expectations are the premise. Deduction from controlled-law equality still requires the finite word regularity specified earlier; \eqref{eq:commonmoment} alone is not asserted to prove it. The exponent 22 is a conservative sufficient bound, not an optimal or necessary threshold. The neighborhood depends on $K$. At $g=0$ the conclusion is only $d=0$: the Gaussian cloak remains.

\begin{proof}
\emph{Polynomial stationarity.} For a polynomial $p$ of degree $m\le18$, apply compact-test stationarity to $\chi_Rp$, where $\chi_R$ is one on the radius-$R$ ball and zero outside radius $2R$. The product rule gives
\begin{equation}\label{eq:bootstrapcutoff}
\begin{split}
 \widetilde\mu(\chi_RL_{u,d}p)
 =-\widetilde\mu\{pL_{u,d}\chi_R
       +2(Q\nabla\chi_R)\cdot\nabla p\}.
\end{split}
\end{equation}
The cubic drift boundary term has growth at most $m+2\le20$ on the annulus; all other terms have smaller degree. Coefficients are bounded in a fixed small parameter box. The common 22nd moment bounds these degree-20 tails by $C K/R^2$. Letting $R\to\infty$ proves $\widetilde\mu L_{u,d}p=0$ uniformly for the finitely many polynomial tests below.

\emph{The finite OU inverse.} Define $P_up$ by
\begin{equation}\label{eq:finiteou}
 L_uP_up=p-\nu_up,\qquad P_up(0)=0.
\end{equation}
On each positive homogeneous degree the drift block is invertible, with eigenvalues equal to negative sums of eigenvalues of $A$. The diffusion lowers degree by two. Finite triangular back substitution therefore constructs $P_u$ without increasing degree. For any fixed degree its coefficients depend polynomially on $u$ and are bounded on $|u|\le1/10$. No common infinite-dimensional inverse estimate is used.

Set $S=B_dP_u$. Twice applying polynomial stationarity gives the exact identity
\begin{equation}\label{eq:twopoisson}
\begin{split}
 \widetilde\mu p
 &=\nu_up-\widetilde\mu Sp\\
 &=\nu_up-\nu_uSp+\widetilde\mu S^2p.
\end{split}
\end{equation}
Each $S$ raises state degree by at most two and is linear in $d$. For $\deg p\le16$, the two stationarity tests have degrees at most 16 and 18, and the last expectation has degree at most 20. Its absolute value is bounded by $C_K\norm{d}_\infty^2$.

\emph{The fixed-$u$ value expansion.} Each word polynomial $p_{u,d}=W(L_{u,d},D,Y)1$ is an exact polynomial in $d$, with state degree at most $\#Y+2\#L-\#D\le16$. Split it into constant, linear and higher coefficient degrees,
\begin{equation}
 p_{u,d}=p_0(u)+p_1(u,d)+p_{\ge2}(u,d).
\end{equation}
Apply \eqref{eq:twopoisson} to $p_0$, its one-step version to $p_1$, and the moment bound directly to $p_{\ge2}$. The exact remainder is
\begin{equation}
 \widetilde\mu S^2p_0-\widetilde\mu Sp_1
                         +\widetilde\mu p_{\ge2},
\end{equation}
and it is $O_K(\norm{d}_\infty^2)$. The linear part is $\nu_up_1-\nu_uB_dP_up_0$, precisely the first-response matrix $F(u)d$.

The reference Gibbs laws have uniformly bounded moments for $0\le g\le g_0$: their Gaussian-dominated numerator and a positive normalization lower bound suffice. Apply the same expansion at $(u,d)=(0,g c_{\rm ref})$. The Gaussian word baseline is exactly independent of $u$, not merely equal to first order. Consequently
\begin{equation}\label{eq:uniformvalue}
\begin{gathered}
 \widetilde M=F(u)d-g r+\mathcal E(g,u,d),\\
 \norm{\mathcal E}_\infty\le C_K(\norm{d}_\infty^2+g^2),
 \qquad r=F(0)c_{\rm ref}.
\end{gathered}
\end{equation}
In particular there is no $O(u^2)$ error independent of $d,g$. No differentiation of $\widetilde\mu$ was required.

\emph{Absorption before division.} On the 37-dimensional slice, \eqref{eq:complement} and continuity give $\norm{F_I(u)d}_\infty\ge\alpha\norm{d}_\infty$ for small $|u|$, with $\alpha>0$. Put $D_0=\norm{d}_\infty$ and $\beta=\norm{r_I}_\infty$. Complement matching gives
\begin{equation}
 \alpha D_0\le\beta g+C_K(D_0^2+g^2).
\end{equation}
Choose $D_0$ so that $C_KD_0\le\alpha/2$ and $g$ so that $C_Kg\le1$. Then $D_0\le2(\beta+1)g/\alpha=K_1g$. This estimate includes $g=0$ and assumes no preliminary bound on $d/g$.

For $g>0$, $T_*c_{\rm ref}=r_I$ on the slice gives
\begin{equation}
 T_*(d-g c_{\rm ref})=(T_*-F_I(u))d-\mathcal E_I.
\end{equation}
Since $\norm{T_*-F_I(u)}_\infty\le C_F|u|$, multiplication by $T_*^{-1}$ and division by $g$ prove \eqref{eq:bootstrapbounds}. These are uniform pointwise estimates and hence apply to nondifferentiable sequences with arbitrary initial ratios $d/g$.

\emph{Join to the normalized theorem.} Shrink $\epsilon_K$ so the estimates put $c=d/g$ inside the neighborhood of Theorem~\ref{thm:local}, with $g,u$ small enough for that theorem. The inward normalized cone has a unique stationary law by Appendix~\ref{app:response}. Thus the original $\widetilde\mu$ is the invariant law used in that response theorem. Equality of all 39 words now gives $u=0$ and $c=c_{\rm ref}$. The actual $C^5$ response and mixed-jet factorization used at this final step remain the separate hand argument already given; they do not follow from the 22nd-moment estimate alone.
\end{proof}
The bounded near-identity linear transformations in \eqref{eq:unnormalizedchart} preserve a common finite-moment bound up to a fixed factor. Thus the theorem transfers locally to physical coefficients, modulo hidden rotation, within the known-dimensional odd-linear/cubic, unit-physical-diffusion class of \eqref{eq:unnormalizedchart}.

\begin{corollary}[A common-confinement class]\label{cor:radial}
The common-moment hypothesis in Theorem~\ref{thm:bootstrap} holds uniformly for stationary competitors with a common radial bound $x\cdot b(x)\le K_0-a|x|^2$, $a>0$, and bounded constant diffusion. In particular it holds, for small linear coefficients, if the homogeneous cubic residual obeys
\begin{equation}\label{eq:nonoutward}
 x\cdot d^{(3)}(x)\le0\qquad(x\in\R^3).
\end{equation}
This class need not initially satisfy any bound on $\norm{d}_\infty/g$.
\end{corollary}
\begin{proof}
Write $s=1+|x|^2$, $V=s^{11}$, $Q\le qI$, and $\tr Q\le t$. The chain rule gives
\begin{equation}
\begin{split}
 L_{u,d}V&=22s^{10}x\cdot b+22\tr(Q)s^{10}
                     +440x^{\top}Qx\,s^9\\
 &\le-22aV+C_0V^{10/11}\le-11aV+C_1,
\end{split}
\end{equation}
where $C_0=22(K_0+a)+22t+440q$ and $C_1$ is finite and common. To justify integration without presupposing the moment, choose a smooth nonincreasing cutoff $\chi$, equal to one on $[0,1]$ and zero on $[2,\infty)$, and let $\varphi_N'(v)=\chi(v/N)$. The function $\varphi_N(V)$ minus its exterior constant is a compact smooth test, and $\varphi_N''\le0$. Therefore stationarity implies
\begin{equation}
 11a\,\widetilde\mu[\varphi_N'(V)V]\le C_1.
\end{equation}
Monotone convergence as $N\to\infty$ gives $\widetilde\mu V\le C_1/(11a)$. Finally, \eqref{eq:nonoutward} and small linear coefficients give
\begin{equation}
 x\cdot b(x)\le-(2-\sqrt2-9\norm{d}_\infty)|x|^2,
\end{equation}
which supplies a fixed positive $a$ locally.
\end{proof}
Condition~\eqref{eq:nonoutward} is an extra restriction on the competitor class, not a consequence of small coefficients. Neither this corollary nor Theorem~\ref{thm:bootstrap} establishes the conclusion for merely ergodic competitors with uncontrolled stationary moments, for a larger state dimension, or from approximate finite data.

\section{Evidence and formal scope}\label{sec:verification}
The global proof proceeds from a cyclic multiplier frame to a pointwise metric, an affine map, and the full drift. The local proof uses normalized stationary response, an invertible complement, exact first-order tangency, and two transverse obstruction directions. The entrance argument adds a finite fixed-$u$ Poisson identity and moment estimates before invoking that normalized theorem.

The finite checks support specific steps. Independent regeneration from the displayed generator, words, finite OU Poisson solves and Gaussian moments verifies every entry of the first-response matrix and the exact Gaussian baseline cancellation. Fresh reruns of the two retained nonlinear coefficient engines verify the saved mixed coefficients; the second engine takes proposed retuning vectors as inputs and independently checks their response, rather than discovering another retuning solution. Neither check proves differentiability or the factored analytic remainder.

Lean verifies specified finite inverse, cancellation, transversality, reflection and scalar identities, together with conditional exclusion and finite-use expectation implications. It does not formalize the controlled-law-to-word bridge, integration and cutoff limits, the actual $C^5$ response theorem, or global rigidity. Those remain written mathematical arguments, including Appendix~\ref{app:response}. Appendix~\ref{app:reproduce} records the separate historical and current evidence inventories, builds and review limits.

\section{Discussion}\label{sec:discussion}
For a cyclic quartic, a calibrated scalar port can identify the full drift within a fixed same-dimensional polynomial class. Nonlinearity supplies a coordinate frame only when its contraction reaches all directions. The separable trimer shows that failure of this sufficient criterion need not end the analysis, but the replacement result remains local, with a different proof and a common-moment restriction.

Several boundaries remain substantive. Extra dimensions can leave orthogonal hidden directions outside the recovered frame. State-dependent diffusion invalidates the constant-metric argument. The calibration $\Sigma e_1=e_1$ cannot be replaced by a scalar variance measurement. The finite word bounds require exact high derivatives and do not imply finite-bandwidth feasibility, robust estimation, or optimal sample complexity. The local theorem now derives $d=g c$ with $c$ near $c_{\rm ref}$ for matching competitors in each fixed common-moment class. It does not control families whose stationary moments diverge, and no global rigidity theorem for the full separable family is proved.

The conditioning in \eqref{eq:conditioning} further separates exact uniqueness from practical resolution. A model may be identifiable at every positive nonlinear strength while this particular reconstruction becomes arbitrarily sensitive near the linear limit. Quantitative stability and statistically usable certificates therefore remain distinct problems. The remaining historical comparison requires the Taylor--Pavon full texts and the complete Hijab works discussed by Veeravalli and Raginsky~\cite[Section 4.2]{vr2025}. The available Hijab preview supports the direct attribution above, but does not close that comparison.

\section*{Author contribution and AI assistance}
Mark Gladden directed and supervised the research and publication workflow through EQP AI, commissioning successive development, critical review, scoped formalization, and manuscript preparation.

OpenAI models contributed substantively to mathematical derivations, proof development, code, exact computations, literature comparison, criticism, Lean formalization, and writing. The retained research and review records distinguish those contributions and their verification limits. Internal AI criticism is not external human peer review; the analytical arguments outside the stated formal scope have not been independently validated by an external mathematical referee.

\appendix
\section{Gaussian and nonlinear controls}\label{app:gaussian}
\subsection{Complete linear covariance family}
For clarity allow $k$ conjugate coordinate ports, represented by $B\in\R^{n\times k}$ with $B^{\top}B=I$, and suppose $(A,B)$ is controllable. Take symmetric $X$ with $XB=XAB=0$. Then $Q=I+(AX+XA)/2$ satisfies $QB=B$. If $Q>0$, the Lyapunov integral gives
\begin{equation}\label{eq:lyapintegral}
 C=2\int_0^\infty e^{-At}Qe^{-At}\dd t=A^{-1}+X>0.
\end{equation}
The whitening $S=Q^{-1/2}$ satisfies $SB=B$ and $B^{\top}S=B^{\top}$. The physical model has drift matrix $SAS^{-1}$, unit diffusion, and covariance $SCS^{\top}$. Pulling its output data into intermediate coordinates gives identical response and covariance because $XB=0$.

Conversely, let a stable minimal $n$-dimensional unit-diffusion linear realization with port $B,B^{\top}$ match both the transfer function and stationary output covariance. Minimal deterministic realization uniqueness gives $\widetilde A=SAS^{-1}$, $SB=B$, and $B^{\top}S^{-1}=B^{\top}$. The last equality also implies $B^{\top}S=B^{\top}$, so $S$ does not mix port and hidden coordinate subspaces. Pull back its covariance and noise:
\begin{equation}
 Q=S^{-1}S^{-\top},\qquad
 C=S^{-1}\widetilde C S^{-\top},\qquad AC+CA=2Q.
\end{equation}
The covariance equality is $B^{\top}e^{-At}(C-A^{-1})B=0$ for all $t\ge0$. Observability of $(B^{\top},A)$ implies $XB=0$, where $X=C-A^{-1}$. Applying the Lyapunov equation to $B$, using $QB=B$, then gives $XAB=0$. This proves completeness of the family modulo hidden orthogonal coordinate changes. It is the calibrated version of covariance/Lyapunov realization freedom~\cite{vds1984}, not a new general realization principle.

If $m=n-\rank[B,AB]$, the allowed infinitesimal $X$ form the symmetric operators on $\operatorname{span}(B,AB)^\perp$, of dimension $m(m+1)/2$. Thus $k<n/2$ prevents a universal equilibrium certificate in this unknown minimal linear class. This is a necessary port-count bound, not a claim that half the coordinates always suffice.

\subsection{Controlled laws and stationary preparation}
For a stationary free output path $y_{\rm free}$, variation of constants yields
\begin{equation}\label{eq:volterra}
 y(t)=y_{\rm free}(t)+\int_0^t B^{\top}e^{-A(t-s)}B
             f(s,y_{[0,s]})\dd s.
\end{equation}
The Gaussian free-path law and kernel are the same in both models. Any common well-posed causal map, including one with independent controller randomness, therefore has the same output law. This statement assumes the corresponding controlled equation is well posed; it does not grant arbitrary ill-posed feedback.

For preparation by a static observed potential $U(B^{\top}x)$, let $J=(AX-XA)/2$. The identities
\begin{equation}
 (Q+J)C^{-1}=A,\quad QB=B,\quad JB=0
\end{equation}
give drift $-(Q+J)\nabla V_X$, where $V_X=x^{\top}C^{-1}x/2+U(B^{\top}x)$. Its invariant density is proportional to $e^{-V_X}$; the current $-J\nabla V_Xe^{-V_X}$ is divergence free by skew symmetry. This density is the free Gaussian initial density tilted by the same observed function in both models. The common free output path law survives the tilt, so \eqref{eq:volterra} also proves equivalence from this accessible stationary preparation, whenever normalization and well-posedness hold.

\subsection{Entropy and the singular endpoint}
The intermediate current velocity is $-JC^{-1}x$, giving \eqref{eq:gaugeentropy}. If it vanishes then $J=0$, so $X$ commutes with $A$. As $XB=0$, it annihilates every $A^jB$, hence $X=0$ by controllability.

For a nonzero ray $X_s=sX$, set $D_X=(AX+XA)/2$. This matrix is indefinite. If it were positive semidefinite, \eqref{eq:lyapintegral} applied to $X=2\int e^{-At}D_Xe^{-At}\dd t$ and $XB=0$ would give $D_X^{1/2}e^{-At}B=0$ for all $t$, contradicting controllability; the negative semidefinite case is identical. The interval where $Q_s=I+sD_X>0$ therefore has finite endpoints.

At such an endpoint, $Q_*$ is singular but $C_*>0$. Otherwise the Lyapunov integral would give $Q_*^{1/2}e^{-At}v=0$ for a nonzero null vector of $C_*$. Since $Q_*B=B$, this contradicts observability. For a nonzero $q\in\ker Q_*$, $J_*q=0$ would imply $AC_*q=(Q_*+J_*)q=0$, also impossible. Thus a current component remains in a direction where $Q_s^{-1}$ diverges, while $C_s^{-1}$ stays positive definite. It follows that $\sigma(sX)\to\infty$. Each interior member has finite rates and positive definite noise; the limiting whitening is excluded and does not obey a uniform physical-drift bound.

\subsection{The middle-only quartic}
For \eqref{eq:trimer}, use the intermediate two-coordinate projection $B=[e_1,e_2]$. Here $XB=0$, so its free Gaussian path covariance and response kernel agree, although $QB\ne B$ for the second column. The latter fact is why this auxiliary comparison must not be described as two calibrated physical ports after whitening.

Let $U(q)=g_1q_1^4/4+g_2q_2^4/4$. The projected nonlinear equation is the common Volterra equation with forcing $-\nabla U(q)+(f,0)^{\top}$. The invariant density is
\begin{equation}\label{eq:middlerho}
 \rho_u(x)=Z_u^{-1}\exp\{-\tfrac12x^{\top}C(u)^{-1}x-U(B^{\top}x)\}.
\end{equation}
In this special case $(Q+J)B=B$, which verifies stationarity as before. The same initial tilt establishes equality from the nonlinear stationary laws. Direct multiplication gives
\begin{equation}
 J^{\top}Q^{-1}J=
 \frac{u^2}{1-4u-u^2}
 \begin{pmatrix}0&0&0\\0&1&u\\0&u&1-4u\end{pmatrix}.
\end{equation}
Integration by parts against \eqref{eq:middlerho} replaces the quadratic gradient expectation by the corresponding Hessian trace, equal to $4+3g_2\E[x_2^2]$. This proves \eqref{eq:middleentropy}. All boundary terms vanish under the confining density; the first two-coordinate marginal, including $\E[x_2^2]$, is independent of $u$.

\section{The efficient odd cubic certificate}\label{app:cubic}
For an arbitrary odd cubic competitor define constant matrices
\begin{equation}
 H_{ij}=\partial_1^2\partial_jb_i,\qquad
 C_{ij}=\partial_1\partial_i\partial_jb_1.
\end{equation}
Only $C$ is necessarily symmetric. Direct commutator differentiation in \eqref{eq:cubic-recursion} gives
\begin{equation}\label{eq:cubicform}
 D_k=(H^ke_1)\cdot\nabla,\qquad
 Y_k=M_{(CH^{k-1}e_1)\cdot x}\quad(k\ge1).
\end{equation}
The cubic degree cap makes the derivative directions constant; oddness removes affine offsets from the multiplication functions. For the gradient reference $C=H=H^{\top}$, so derivative and multiplication directions coincide.

Write competitor directions as $D_i=\widetilde d_i\cdot\nabla$ and $Y_i=M_{\widetilde a_i\cdot x}$. The measured scalar constants
\begin{equation}\label{eq:GR}
 G_{ij}=\tfrac12\ell([[L,Y_i],Y_j]),\qquad
 R_{ij}=\ell([D_i,Y_j])
\end{equation}
are $\widetilde a_i\cdot\widetilde a_j$ and $\widetilde d_i\cdot\widetilde a_j$, respectively. Equality with the reference $G=R=K^{\top}K>0$ first makes the $\widetilde a_i$ a basis, and then forces $\widetilde d_i=\widetilde a_i$. Thus $\widetilde K=OK$ for an orthogonal $O$ with $Oe_1=e_1$. No conjugacy of the competitor frame was assumed.

Set $q_i=Y_i1$ and $P_j=\sum_k(G^{-1})_{jk}D_k$. Then $[P_j,Y_i]=\delta_{ji}I$ in both models. The drift multipliers are
\begin{equation}
 B_i=[L,Y_i]-2D_i=M_{\beta_i(q)}.
\end{equation}
Each $\beta_i$ is odd cubic. Its constant cubic tensor and linear coefficients are the operators
\begin{equation}\label{eq:extract}
\begin{split}
 c_{ijkl}I&=[P_l,[P_k,[P_j,B_i]]],\\
 a_{ij}I&=[P_j,B_i]-\tfrac12\sum_{k,l}c_{ijkl}Y_kY_l.
\end{split}
\end{equation}
Their scalar expectations identify their values, because these operators are already known to be constant in both models. Hence
\begin{equation}
 \beta_i(q)=\sum_j a_{ij}q_j+\tfrac16\sum_{jkl}c_{ijkl}q_jq_kq_l
\end{equation}
is the same in both models, proving Proposition~\ref{prop:cubic}.

The recursions give $|D_k|,|Y_k|\le3k+1$. With $s=3n-2$, \eqref{eq:extract} uses at most $4s+1=12n-7$ letters. Expanded $D_k$ have no $Y$ letters; $Y_k$ and $B_i$ have at most one. Only the Gram data and quadratic subtraction use two. Thus controlled first and second moments suffice. The argument does not make passive covariance or ordinary linear response sufficient.

The same construction can be used without an equilibrium reference: $G>0$ and $R=G$ are sufficient to reconstruct an odd cubic drift up to a hidden orthogonal change. Reversibility still requires a separate test, such as vanishing of the polynomial curl of $G^{-1}\beta$ together with a normalizable gradient potential. Matching the frame by itself does not certify equilibrium.

\section{The finite separable certificate}\label{app:certificate}
\subsection{Coefficient and word order}
For each drift component $j=1,2,3$, list the exponents in the following order:
\begin{equation}\label{eq:basis}
\begin{gathered}
 (0,0,1),(0,1,0),(1,0,0),\\
 (0,0,3),(0,1,2),(0,2,1),(0,3,0),\\
 (1,0,2),(1,1,1),(1,2,0),\\
 (2,0,1),(2,1,0),(3,0,0).
\end{gathered}
\end{equation}
Concatenate the three blocks and number coefficients $0,\ldots,38$. Coefficient $c_k$ multiplies $x^\alpha\partial_j$ in the corresponding position. Thus $c_{\rm ref}$ has $-1$ at positions $12,19,29$ and zero elsewhere, whereas the coordinate restrictions remove positions $27,28$.

The 39 words below are numbered from zero and act on $1$ from right to left. Their maximum length is 13, and they have at most four output multiplications. The table is generated from the retained certificate rather than retyped.
\begin{center}
\small
\begin{tabular}{@{}r@{\ }l@{\qquad}r@{\ }l@{}}\toprule
Row & Word & Row & Word\\\midrule
0 & \texttt{YY} & 20 & \texttt{DDLDYLDLLY}\\
1 & \texttt{DYDLY} & 21 & \texttt{DLLDYLLLY}\\
2 & \texttt{YDDLY} & 22 & \texttt{DLYDLLLLY}\\
3 & \texttt{DDDDLYY} & 23 & \texttt{DDLDLLLLYDY}\\
4 & \texttt{YLLY} & 24 & \texttt{DLDYDDLLLLY}\\
5 & \texttt{DYLDLY} & 25 & \texttt{DDLDLDLLYLY}\\
6 & \texttt{DDYLLY} & 26 & \texttt{YDLLDLLLLY}\\
7 & \texttt{DLDYLY} & 27 & \texttt{DDLLLLLYLY}\\
8 & \texttt{DDDYDLLY} & 28 & \texttt{DLLLDLLLLYY}\\
9 & \texttt{DDDLDYLY} & 29 & \texttt{DDLLDLLLDLLYY}\\
10 & \texttt{YLLLY} & 30 & \texttt{YYYY}\\
11 & \texttt{YDLLDLY} & 31 & \texttt{YLLYYY}\\
12 & \texttt{DYLDLLY} & 32 & \texttt{YLLLYYY}\\
13 & \texttt{DLDDDLYLY} & 33 & \texttt{YLYLLYY}\\
14 & \texttt{DDDLLDLYY} & 34 & \texttt{YLLYYLLY}\\
15 & \texttt{DDLDLYDLY} & 35 & \texttt{DDLLLYYLYY}\\
16 & \texttt{YLLLLY} & 36 & \texttt{DLDLLYYLYLY}\\
17 & \texttt{YDLLDLLY} & 37 & \texttt{DLLYLLLDLYYY}\\
18 & \texttt{DLDLYLLY} & 38 & \texttt{DDLYLLLLLYYLY}\\
19 & \texttt{DLLLLDYY} &  & \\
\bottomrule\end{tabular}
\end{center}

For a fixed cloak, the unperturbed law is the centered Gaussian with covariance $C(u)=A^{-1}-2u e_3e_3^{\top}$. First response satisfies
\begin{equation}\label{eq:linearresponse}
 \mu'_cL_up=-\mu_u B_cp,\qquad \mu'_c1=0.
\end{equation}
On polynomials modulo constants, the OU generator has invertible positive-degree blocks because its drift eigenvalues are stable. For $W=T_1\cdots T_m$,
\begin{equation}\label{eq:wordresponse}
\begin{split}
 \partial_g\ell_g(W)|_{g=0}={}&\mu'_c(W1)\\
 &+\sum_{k:T_k=L}\mu_u(T_1\cdots T_{k-1}B_cT_{k+1}\cdots T_m1).
\end{split}
\end{equation}
At most four $Y$ letters and one cubic insertion require state degree at most six. This is an exact finite degree bound, not a moment closure. The matrix $F(u)$ is defined by \eqref{eq:linearresponse}--\eqref{eq:wordresponse}; its columns follow \eqref{eq:basis}. Its entries have degree at most three in $u$. One can prove this by assigning state coordinates weight one and $u$ weight two: the $u$-dependent diffusion lowers state degree by two, while a cubic insertion raises it by two. Wick averaging and the triangular Poisson inverse preserve the filtration.

The saved polynomial $F$ and left-null vector establish \eqref{eq:fixedobstruction} exactly. The older contraction had the extra factor $8u-1$. Adding row 38, \texttt{DDLYLLLLLYYLY}, and taking a polynomial B\'ezout combination removes this spurious blind point. Formal evaluations at nonphysical values of $u$ used for interpolation are algebraic evaluations only; the obstruction itself is restricted to \eqref{eq:interval} and actual first-response-regular families.

\subsection{Chart tangents and the complement}
Let $\dot Q=\partial_uQ$ and
\begin{equation}
 J_{\rm rot}=\begin{pmatrix}0&0&0\\0&0&-1\\0&1&0\end{pmatrix}.
\end{equation}
At the linear reference, rotation and whitening tangents in physical drift are
\begin{equation}
\begin{split}
 K_{\rm rot}&=AJ_{\rm rot}-J_{\rm rot}A
    =\begin{pmatrix}0&0&1\\0&-2&0\\1&0&2\end{pmatrix},\\
 K_{\rm cloak}&=(\dot Q A-A\dot Q)/2
    =\begin{pmatrix}0&0&1/2\\0&0&-2\\-1/2&2&0\end{pmatrix}.
\end{split}
\end{equation}
In coefficient positions $(27,28)$ their columns give
\begin{equation}
 \begin{pmatrix}0&2\\1&-1/2\end{pmatrix},\qquad \det=-2.
\end{equation}
These are derivatives of the unnormalized map $\Psi$ in \eqref{eq:unnormalizedchart} at $(u,\phi,d)=(0,0,0)$. Together with the 37 remaining axes this proves a local unnormalized physical coefficient chart. The chart argument alone does not imply that a matching residual drift is $O(g)$; Theorem~\ref{thm:bootstrap} supplies this implication under its common-moment hypothesis.

The complement $T_*$ in \eqref{eq:complement}, its exact rational inverse, $F(0)$, all retuning vectors, and all residual rows are included as machine-readable data. In particular the linear entries of $c_{22}$ are
\begin{equation}\label{eq:linearretuning}
\begin{gathered}
\begin{array}{c|rrr}
 k&0&1&13\\\hline\noalign{\vskip4pt}
 (c_{22})_k&\dfrac{2557}{3328}&\dfrac{15}{416}&-\dfrac{7013}{832}
\end{array}\\[6pt]
\begin{array}{c|rrr}
 k&14&15&26\\\hline\noalign{\vskip4pt}
 (c_{22})_k&-\dfrac{13345}{3328}&-\dfrac{15}{416}&-\dfrac{61683}{3328}
\end{array}
\end{gathered}
\end{equation}
They are part of the full odd linear/cubic model and are not discarded in the reduction.

\subsection{Finite coefficient generation}
Let $Pp$ be the polynomial solution of $L_0Pp=p-\mu_0p$, anchored by zero constant term. For $L=L_0+\mathcal K$ and its invariant law, cutoff stationarity gives the exact finite identity
\begin{equation}\label{eq:finitepoisson}
 \mu p=\sum_{j=0}^{N}(-1)^j\mu_0(\mathcal K P)^jp
       +(-1)^{N+1}\mu(\mathcal K P)^{N+1}p.
\end{equation}
Here $\mathcal K=uU+gB_c$; each application raises state degree by at most two. Uniform moments on \eqref{eq:cone} bound the finite remainder. Expanding the word polynomials as well yields their value coefficients at $(g,u)=(0,0)$, and solving all complement rows determines the retunings uniquely to the displayed orders.

One exact implementation uses sparse polynomial Poisson blocks. A separately written implementation takes the first engine's retuning vectors as proposed inputs, solves the stationary moment equations in the opposite orientation, and checks five rational slopes, sufficient to determine the homogeneous polynomials through total degree four. It independently verifies the resulting stationary responses rather than independently discovering the retuning solution. It also compares 22 reference monomial expansions with the normalized Gibbs tilt. Both engines were freshly rerun successfully during the independent internal manuscript review, with all saved scientific coefficient fields matching; the supplement preserves the actual scripts, loader-only adaptation, outputs, and logs. The finite degree justification is what makes those slope checks complete for the jet; they are not evidence for a factored analytic remainder on all shrinking scales.

Once Appendix~\ref{app:response} establishes actual $C^5$ regularity, the finite expansion \eqref{eq:finitepoisson} identifies actual Taylor coefficients. The implicit-function theorem's unique complement then identifies the computed reduced coefficients with derivatives of $T_{\rm red}$. This is the link that purely algebraic agreement does not supply by itself.

\section{Finite stationary response}\label{app:response}
This appendix gives the analytic bridge used in Theorem~\ref{thm:local}. It concerns finitely many stationary expectations, not $C^5$ densities in weighted $L^1$. We use uniform Harris mixing~\cite{hm2011}, local lower kernel bounds~\cite{aronson1968}, and local elliptic estimates~\cite{haslhofer}. Classical stationary differentiability and linear-response results provide context~\cite{bsv2016,hairermajda2010}, but their first-response statements are not being cited as a fifth-order theorem. The finite loss-of-weights argument below supplies the additional step. Poisson equations for recurrent diffusions are a standard framework~\cite{pv2005}; the parameter-uniform cubic-growth estimates are checked here.

\begin{lemma}[Finite stationary word response]\label{lem:finite-response}
Let $L_\theta$ be \eqref{eq:chart}, with $\theta=(g,u,c)$ in the cone \eqref{eq:cone}, and let $W$ range over the 39 words of Appendix~\ref{app:certificate}. On a smaller relative neighborhood of $(0,0,c_{\rm ref})$, each map
\[
 \theta\longmapsto\mu_\theta(W_\theta1)
\]
and their alternative-minus-reference vector $M$ are $C^5$. At $g=0$, $g$ derivatives are right derivatives; all mixed derivatives of total order at most five extend continuously from $g>0$. Tangential parameters $u,c$ have two-sided neighborhoods in their stated slice. The finite bounds below are uniform on smaller closed parameter sets. No differentiability of densities in weighted $L^1$ is asserted.
\end{lemma}
\begin{proof}
The next five steps establish the estimates, exact difference identities, and finite induction used by the lemma.

\subsection{Uniform inward drift and moments}
Write $\theta=(g,u,c)$ and $\lambda=2-\sqrt2$. Since $\norm{\dot Q}_2=2+\sqrt5<5$, \eqref{eq:cone} implies
\begin{equation}\label{eq:elliptic}
 \tfrac12 I\le Q(u)\le\tfrac32 I.
\end{equation}
There are at most nine linear and thirty cubic perturbation coefficients. With $\epsilon=1/180$ and $g\le1$,
\begin{equation}\label{eq:radial}
\begin{split}
 x\cdot b_\theta(x)
 &\le-(\lambda-9\epsilon)|x|^2
              -g(1/3-30\epsilon)|x|^4\\
 &\le-\tfrac\lambda2|x|^2-\tfrac g6|x|^4.
\end{split}
\end{equation}
The quadratic contraction persists at $g=0$; no uniform quartic coercivity is needed there. For $V_m=(1+|x|^2)^{m/2}$, $m\ge2$,
\begin{equation}\label{eq:polylyap}
\begin{split}
 L_\theta V_m={}&m V_{m-2}x\cdot b_\theta
 +m\tr(Q)V_{m-2}\\
 &+m(m-2)x^{\top}Qx V_{m-4}
 \le-a_mV_m+K_m,
\end{split}
\end{equation}
with positive $a_m$ and finite $K_m$ uniform in the outer cone. The negative quadratic term absorbs the lower-order positive terms outside a common ball. Stopped It\^o estimates yield nonexplosion and, at each fixed $m$, uniform stationary moments. Applying the same calculation to $e^{\alpha|x|^2}$ for small fixed $\alpha>0$ also gives a uniform exponential moment. Bounded port forcing changes only constants. These estimates justify the controlled finite word identities but do not alone prove parameter differentiability.

\subsection{Localized minorization}
For any $\tau>0$, integrate \eqref{eq:polylyap} to obtain the sharper skeleton drift bound
\begin{equation}\label{eq:skeleton}
 P_\tau V_m\le\rho_mV_m+\frac{K_m}{a_m}(1-\rho_m),
 \qquad \rho_m=e^{-a_m\tau}.
\end{equation}
Choose a Harris threshold $R_m>2K_m/a_m$ independently of $\tau$. The set $\{V_m\le R_m\}$ is contained in a closed ball $K_m^0$. Nest that ball strictly inside a larger ball $K_m^1$, itself strictly inside a smooth bounded ball $\Omega_m$. These inclusions provide fixed positive distances from all endpoints and intervening segments to the boundary.

On $\Omega_m$ the diffusion is uniformly elliptic and every needed drift or lower-order coefficient is uniformly bounded over the compact parameter set. The local Dirichlet-kernel lower bound in Aronson's Theorem 8~\cite{aronson1968}, printed p.~670, applies in this smooth bounded-coefficient specialization. Take the theorem's convex interior domain to be $\Omega'_m=\operatorname{int}K_m^1$, while both endpoints lie in $K_m^0$. Write $d_m=\operatorname{dist}(K_m^0,\partial\Omega'_m)>0$ and fix a time-cylinder length $T_0>0$. A common choice
\begin{equation}
 0<\tau_m\le\min\{T_0/2,\ T_0d_m^2/16\}
\end{equation}
satisfies its endpoint-distance time restriction with slack. The separate positive distance from $\Omega'_m$ to $\partial\Omega_m$ controls the local-bound constants. Thus time one is not inferred to be admissible merely by lengthening a time cylinder. The resulting positive kernel lower bound is uniform for endpoints in $K_m^0$ and for all parameters.

The unrestricted kernel dominates the killed kernel. Thus, for normalized Lebesgue measure $\nu_m$ on a smaller interior ball, there is $\varepsilon_m>0$ such that
\begin{equation}\label{eq:minorization}
 P_{\tau_m}^\theta(x,\cdot)\ge\varepsilon_m\nu_m(\cdot)
 \quad\hbox{for }V_m(x)\le R_m,
\end{equation}
uniformly in $\theta$. The drift threshold in \eqref{eq:skeleton} remains valid if $\tau_m$ is small, so selecting the time does not create a circular requirement for ever larger balls. No global bounded-cubic-drift heat-kernel estimate is used.

The weighted Harris theorem~\cite[Theorem 1.2]{hm2011}, with this common drift/minorization pair, gives uniqueness of the invariant probability and
\begin{equation}\label{eq:mixing}
\begin{gathered}
 |P_t^\theta f(x)-\mu_\theta f|
 \le C_m e^{-\gamma_m t}V_m(x)\norm{f}_{0,m},\\
 \sup_\theta\mu_\theta V_m<\infty.
\end{gathered}
\end{equation}
Full support follows separately from elliptic kernel positivity. Given a nonempty open set, choose an interior ball in it and a compact ball with positive invariant mass. Apply the localized killed-kernel argument on a larger bounded ball containing both. At a common admissible positive time the transition probability into the first ball is positive from the second, so invariance gives positive mass to the open set. Thus topological full support is not attributed to Harris alone.

Interpolation between skeleton times uses \eqref{eq:polylyap}. Here
\begin{equation}
 \norm{f}_{k,m}=\max_{|\alpha|\le k}\sup_x
           \frac{|\partial^\alpha f(x)|}{(1+|x|)^m};
\end{equation}
using $V_m$ changes constants only. They may grow with $m$, which is harmless for a fixed finite calculation.

\subsection{An anchored Poisson inverse}
Define
\begin{equation}\label{eq:anchored}
\begin{split}
 R_\theta f&=-\int_0^\infty(P_t^\theta f-\mu_\theta f)\dd t,\\
 G_\theta f&=R_\theta f-R_\theta f(0).
\end{split}
\end{equation}
Then
\begin{equation}\label{eq:poisson}
 L_\theta G_\theta f=f-\mu_\theta f,\qquad
 G_\theta f(0)=0,\quad G_\theta1=0.
\end{equation}
To justify the equation without differentiating an infinite integral in space, truncate at $T$. The finite integral solves $Lh_T=f-P_Tf$ in distributions. Mixing gives locally uniform convergence of both sides, so the limit solves \eqref{eq:poisson} distributionally; local elliptic regularity then applies.

At each $x$ use radius $r_x=\tfrac14(1+|x|)^{-3}$ and rescale $y=x+r_xz$, $|z|<2$. The rescaled drift is $r_xb_\theta(x+r_xz)$; its $j$th derivative is $r_x^{j+1}\partial^jb_\theta$. For the bounded cubic coefficient family these quantities and their required H\"older norms are uniformly bounded at every fixed order. The diffusion remains uniformly elliptic. Interior Schauder estimates on nested fixed balls, with one spare derivative controlling H\"older norms~\cite[Theorem 0.1]{haslhofer}, give
\begin{equation}\label{eq:lossG}
 \norm{G_\theta f}_{k,m+3k}\le C_{k,m}\norm{f}_{k+1,m}.
\end{equation}
Each spatial derivative costs at most $r_x^{-1}$, hence three powers of $1+|x|$. The anchor subtraction respects the bound. This is a scale-of-spaces estimate with finite losses, not a bounded inverse on one unchanged weighted space.

A polynomial-growth harmonic function with polynomial-growth derivatives satisfies stopped It\^o and, after using higher moments to remove the stopping, $h=P_th$. Mixing makes it constant. Anchoring at zero proves uniqueness for \eqref{eq:poisson} in the class used here.

\subsection{Cross-parameter identities}
For any smooth test $v$ with polynomially bounded derivatives, apply stationarity to $\chi_Rv$, where $\chi_R$ is a smooth cutoff. The extra terms are $vL\chi_R+2\nabla\chi_R^{\top}Q\nabla v$. A cubic drift times $\nabla\chi_R$ costs at most two powers on the cutoff annulus. Uniform moments of sufficiently higher order make these terms vanish. Therefore
\begin{equation}\label{eq:cutoff}
 \mu_\eta L_\eta v=0
\end{equation}
also for cross-parameter tests $v=G_\theta f$ and the further finite compositions used below. All-order moment availability, rather than a fixed order-40 hypothesis, is used at this point.

Let $\mathcal D=L_\eta-L_\theta$. Applying $\mu_\eta$ to \eqref{eq:poisson} and using \eqref{eq:cutoff} gives
\begin{equation}\label{eq:measureidentity}
 (\mu_\eta-\mu_\theta)f=-\mu_\eta\mathcal D G_\theta f.
\end{equation}
Subtracting the two anchored equations and using uniqueness gives
\begin{equation}\label{eq:resolventidentity}
 G_\eta-G_\theta=-G_\eta\mathcal D G_\theta.
\end{equation}
The common spatial anchor matters; separate invariant-mean normalizations would produce an additional constant. No commutation between $L_\theta$ and $L_\eta$ is assumed.

The coefficients of $\mathcal D$ and their fixed-order derivatives are $O(|\eta-\theta|)$ on the compact parameter set. It has differential order at most two and coefficient degree at most three. Thus \eqref{eq:lossG} gives
\begin{equation}\label{eq:lossDG}
 \norm{\mathcal DG_\theta f}_{k,m+3k+9}
 \le C_{k,m}|\eta-\theta|\norm{f}_{k+3,m}.
\end{equation}
For example, applying this and \eqref{eq:lossG} in \eqref{eq:resolventidentity} yields
\begin{equation}
 \norm{(G_\eta-G_\theta)f}_{k,m+6k+12}
 \le C|\eta-\theta|\norm{f}_{k+4,m}.
\end{equation}
Consequently weighted-test continuity of $\mu$ and weaker-seminorm continuity of $G$ are established before differentiability is claimed.

\subsection{Five actual derivatives with finite losses}
Dividing \eqref{eq:measureidentity} and \eqref{eq:resolventidentity} by a coordinate increment, then using the proved continuity, yields
\begin{equation}\label{eq:derivatives}
\begin{gathered}
 \partial_j(\mu_\theta f)=-\mu_\theta A_jG_\theta f,\\
 \partial_jG_\theta=-G_\theta A_jG_\theta,\qquad
 A_j=\partial_jL_\theta.
\end{gathered}
\end{equation}
A parameter-dependent test has its ordinary extra derivative term. The coefficient family is bilinear only in $g,c$, so derivatives of $L$ above order two vanish. For the induction from order $k$ to $k+1$, differentiating $\mu$ adds a left factor $-A_jG$; differentiating an existing $G$ replaces it by $-GA_jG$; differentiating an $A_i$ produces a second generator derivative (or zero); and differentiating the test gives its ordinary parameter derivative. Repeated product rules therefore give finite sums of terms
\begin{equation}\label{eq:derivativeterms}
 \mu_\theta A_1G_\theta\cdots A_jG_\theta
                   (\partial^\beta f_\theta),\qquad j\le k,
\end{equation}
for derivatives of total order $k$. Each $A_i$ is a nonzero parameter derivative of $L$, not necessarily first order in the parameters.

Telescoping differences of \eqref{eq:derivativeterms} and using the exact identities add at most one factor $\mathcal DG$. Estimate \eqref{eq:lossDG} without its small parameter factor applies to every $A_iG$. This proves existence and continuity of successive difference quotients in finitely weaker seminorms. All spaces and moment orders can be chosen before taking each limit. It does not require a small operator norm for the cubic perturbation on a fixed Banach space.

For $j$ factors, sufficient input differentiability is $3j$ and added growth weight is $9j(j+1)/2$. The budget used here is
\begin{center}
\begin{tabular}{@{}rrrr@{}}\toprule
Factors & Derivatives & Added weight & From weight 20\\\midrule
0&0&0&20\\1&3&9&29\\2&6&27&47\\3&9&54&74\\
4&12&90&110\\5&15&135&155\\6&18&189&209\\\bottomrule
\end{tabular}
\end{center}
For the largest composition, reading from the inner factor outward, the pairs are
\begin{equation}\label{eq:budget}
\begin{split}
 (18,20)&\to(15,74)\to(12,119)\to(9,155)\\
        &\to(6,182)\to(3,200)\to(0,209).
\end{split}
\end{equation}
The actual 39 word polynomials have degree at most 16, using the conservative bound $\#Y+2\#L-\#D$ after application to $1$. All their state derivatives through order 18 and parameter derivatives have bounded coefficients and growth weight 20. Five factors cover fifth derivatives; the sixth controls their differences. A further fixed cutoff margin, for example moments of order $211+\eta$ with $\eta>0$, is available from \eqref{eq:polylyap}. No optimality of these coarse bounds is claimed.

As a finite remainder check, setting $S=\mathcal DG_\theta$ and iterating \eqref{eq:measureidentity} gives
\begin{equation}\label{eq:exactiteration}
 \mu_\eta f=\sum_{j=0}^{N}(-1)^j\mu_\theta S^jf
               +(-1)^{N+1}\mu_\eta S^{N+1}f.
\end{equation}
At $N=5$, the six-factor bound controls the remainder by $O(|\eta-\theta|^6)$. This finite identity does not assert convergence of an infinite series. Actual derivative regularity comes from the preceding continuity and difference-quotient induction, rather than from differentiating a value remainder.

At $g=0$ use right increments. Tangential variables have two-sided neighborhoods; the uniform estimates extend all mixed derivative formulas continuously from the physical interior. Thus $M$ is genuinely $C^5$ on the closed half-neighborhood in the needed one-sided sense. This conclusion neither assumes nor establishes weighted-$L^1$ differentiability of stationary densities.
\end{proof}

\subsection{Reflection and the all-strength tangent}
Since $M(0,u,c)=0$, define
\begin{equation}
 E(g,u,c)=\int_0^1\partial_gM(tg,u,c)\dd t,\qquad M=gE.
\end{equation}
This is $C^4$. For $g<0$ sufficiently small, extend it by
\begin{equation}\label{eq:reflection}
\begin{gathered}
 E_{\rm ext}(g,u,c)=\sum_{j=1}^5a_jE(-jg,u,c),\\
 (a_1,\ldots,a_5)=(15,-40,45,-24,5).
\end{gathered}
\end{equation}
The exact identities $\sum_ja_j(-j)^k=1$ for $0\le k\le4$ match all mixed derivatives through order four. Only this finite-dimensional map is extended. The negative-$g$ quartic density need not exist.

At the reference, the perturbation $\mathcal K_g=[L_g,H_g]$ from \eqref{eq:commutator} is precisely the parameter direction $u'=1,c'=c_{11},g'=0$. From \eqref{eq:derivatives}, \eqref{eq:poisson}, and the cross-parameter cutoff estimate,
\begin{equation}
\begin{split}
 \delta\mu_g(p)&=-\mu_g[L_g,H_g]G_gp\\
 &=\mu_gH_g(p-\mu_gp)=\mu_gH_gp.
\end{split}
\end{equation}
The discarded term $\mu_gL_gH_gG_gp$ is zero by \eqref{eq:cutoff}; its test has the polynomial derivative bounds already proved. This avoids a separate assumption about uniqueness of a signed density response. The port commutations then give \eqref{eq:cancel} for every finite word.

The ordinary implicit-function theorem applied to $E_{{\rm ext},I}$ supplies the complement. At $u=0$ the reference itself solves it, so $c(g,0)=c_{\rm ref}$. Equation~\eqref{eq:cancel} makes $c_{11}$ its $u$ derivative, first for $g>0$ and then at zero by continuity. For $R=E_{J_*}(g,u,c(g,u))$, the integral identity
\begin{equation}
 R(g,u)=u^2\int_0^1(1-t)R_{uu}(g,tu)\dd t
\end{equation}
provides $T_{\rm red}\in C^2$. Identification of its first derivatives by the finite coefficients and Taylor's theorem give exactly \eqref{eq:factored}. The factor $u^2$ has thus been derived from the actual response map, not imposed on an uncontrolled remainder.

\section{Reproducibility and limitations}\label{app:reproduce}
This manuscript edition is \texttt{C161-MOMENT-\allowbreak 20261111-v2}, a source-preserving successor to \texttt{C161-EDITORIAL-\allowbreak 20261105-v2}. The predecessor and its \texttt{C161-SUPP-20261105-v1} review supplement remain unchanged. That supplement contains the exact data, coefficient engines, scientific claim/evidence map, earlier independent internal-review report and separate inherited and scoped Lean evidence. Its earlier manuscript and gate remain historical snapshots; their approval does not transfer automatically to this editorial PDF. Source manifests bind copied research files by SHA-256. The canonical archive and earlier manuscripts are unchanged. These identifiers refer to the retained manuscript snapshots.

The inherited certificate comprises 24 authoritative modules and 110 named theorems, with historical build logs and source/object identity checks; it was not rebuilt in the manuscript review. The November 5 scoped extension comprises 12 authoritative modules, ten containing 101 named theorems, mostly inverse-row certificates. Its accepted pinned-cloud compilation and axiom audits use only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. No proof holes, new axioms, or \texttt{native\_decide} calls were found, and a deliberately wrong determinant sign was rejected. Numeric readback binds the finite literals to unchanged source JSON. The chart certificate is the two-dimensional minor, not a separately compiled full $39\times39$ rank theorem.

The formal component is versioned as \texttt{C161-LEAN-\allowbreak SUPPLEMENT-v1-\allowbreak 2026-11-05}. It provides a separate relocatable, version-pinned build entry point and all source JSON needed by its readback checks. Its reproduction receipt distinguishes fresh-directory execution with already available pinned dependencies from a clean-machine bootstrap. The historical cloud build scripts and logs are preserved as historical evidence, not represented as portable installation instructions. Lean does not establish the analytic remainder hypotheses in its conditional exclusion theorem.

The normalization extension has three additional Lean modules: seven scalar algebra lemmas, three globally conditional abstract expansion identities, and two finite-use conditional identities. All three were independently recompiled with only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The finite-use formulation assumes just the particular expectation identities needed; the global abstract formulation cannot itself be instantiated from a finite moment bound. Neither formulation formalizes integration, the cutoff limit, the OU polynomial construction, physical SDEs or the joined exclusion.

The independent nonblind scientific critique of that extension regenerated all 1,521 first-response entries and all 39 constant-in-$u$ Gaussian baselines without importing an inherited executable. The subsequent whole-manuscript review reran both retained nonlinear coefficient engines in a separate directory: all saved scientific fields, five rational rays and 22 reference monomials matched. This is fresh execution of the retained algorithms, not an independently written second discovery of the retunings or a proof of the analytic response theorem. Exact inputs, outputs, changes and review boundaries are retained in the revision packet.

The figure uses \eqref{eq:interval} and \eqref{eq:exampleH}; no sampled diffusion data enter it. The bibliography records inspected source versions. Seventeen comparison full texts are retained in a separate private research collection, with reading scopes and hashes. They are not included in the manuscript supplement because public redistribution rights have not generally been cleared. Download access is not treated as permission to redistribute a publisher PDF. The two Taylor--Pavon full texts remain unavailable to this review. Only the publisher preview, pp. 425--426, of Hijab's chapter was obtained; the complete chapter and his 1983 conference paper remain uninspected.

The normalization extension and its independent scientific critique are retained separately in \texttt{C161-NORMALIZATION-\allowbreak EXTENSION-20261111}. The current revision map binds its source hashes and three additional Lean modules to Theorem~\ref{thm:bootstrap}. This packet is not a canonical DRE import, a public deposition, or approval of this entire manuscript. The exact November 5 predecessor PDF received a completed independent AI final gate in its preserved pass10 layer. Its historical pass09 pending fields were superseded by that decision, not overwritten. Neither that predecessor approval nor the scoped extension critique approves this revised PDF.

The highest-value unresolved extensions are: normalization beyond a common-moment class; a global criterion for the separable family; robustness to finite data, model error, and noisy measurements; and identification with extra hidden dimensions or state-dependent diffusion. The present proof provides no numerical exclusion radius or entropy estimator. Higher formal tangent orders alone do not settle these questions.

\begingroup\small
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}